\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[margin=30mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{booktabs,longtable}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\RHP}{\mathbb H}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\NN}{\mathbb N}

\newcommand{\ee}{\mathsf{ee}}
\renewcommand{\oe}{\mathsf{oe}}

\DeclareMathOperator{\Rea}{Re}

\title{Real-rootedness of two-label multiset Schett polynomials}
\author{Xuchen Zhang}
\hypersetup{pdftitle={Real-rootedness of two-label multiset Schett polynomials},pdfauthor={Xuchen Zhang}}
\date{}
\begin{document}
\begin{abstract}
Lin and Ma conjectured that every nonzero reduced multiset Schett polynomial obtained by fixing the even-level statistic is real-rooted. For two distinct labels with arbitrary positive multiplicities, we prove that every nonzero slice has only nonpositive real zeros. The proof expresses each slice as a parity transform of a polynomial obtained from two correlated sources. A mixed coefficient kernel preserves their joint half-plane stability. We establish this property in two overlapping ranges of the coefficient index, using a Meixner--Pollaczek generating function in the first range and a differential inequality in the second. Zero slices and degenerate parameter cases are treated separately. The original combinatorial theorem is also formalized in Lean.
\end{abstract}
\maketitle
\section{Introduction}
\label{sec:introduction}

Let $M$ be a finite multiset of positive integers. A weakly increasing
plane tree on $M$ has vertex multiset $M\uplus\{0\}$, root label $0$,
and labels weakly increasing both along every path from the root and
from left to right among the children of each vertex. Let $\mathcal T_M$
denote the set of these trees. The level of a
vertex is its distance from the root. Write $\ee(T)$ and $\oe(T)$ for
the numbers of vertices of even outdegree at even and odd levels,
respectively. In particular, leaves have even outdegree.

Lin and Ma~\cite{LM2025} introduced multiset Schett polynomials in
their study of symmetries of these statistics. Among other results,
they proved partial $\gamma$-positivity and proposed a real-rootedness
conjecture for the one-variable slices
\begin{equation}\label{eq:general-slice}
 \widehat S_{M,i}(t)
   =\sum_{\substack{T\in\mathcal T_M\\
                   \lfloor\ee(T)/2\rfloor=i}}
        t^{\lfloor\oe(T)/2\rfloor}.
\end{equation}
Their Conjecture~5.1 asserts that every nonzero polynomial in
\eqref{eq:general-slice} has only real zeros. We prove the conjecture
when $M$ has two distinct labels.

For positive integers $a,b$, let $\mathcal T_{a,b}$ denote the trees
with vertex multiset $\{0,1^a,2^b\}$, and put
\begin{equation}\label{eq:Q-definition}
 Q_{a,b,i}(t)
   =\sum_{\substack{T\in\mathcal T_{a,b}\\
                   \lfloor\ee(T)/2\rfloor=i}}
       t^{\lfloor\oe(T)/2\rfloor}
       \qquad(i\ge0).
\end{equation}
An increasing relabelling shows that the choice of the two positive
labels is immaterial.

\begin{theorem}\label{thm:main}
For all integers $a,b\ge1$ and $i\ge0$, every nonzero
$Q_{a,b,i}$ has only nonpositive real zeros.
\end{theorem}

The assertion includes nonzero constants and allows multiple zeros
and zeros at the origin. The restriction to two labels is essential
to the proof given here; no conclusion for an arbitrary multiset is
claimed. For example, $\mathcal T_{1,1}$ consists of the path
$0\!\to\!1\!\to\!2$ and the tree whose root has children $1,2$.
Their contributions to $Q_{1,1,0}$ are $1$ and $t$, respectively.

The real-rootedness of a different polynomial on the same tree class
was established by Zhang and Zhao~\cite{ZZ2026}. They enumerate leaves
and use maximal-label deletion to derive an operator to which Rolle's
theorem applies. Their final discussion points out the additional
degree and level parity information needed for
\eqref{eq:general-slice}. Here that information is retained in a pair
of correlated source polynomials and in the three-term coefficient
kernel acting on them.

The analytic ingredients include several established results.
The scalar coefficient polynomial
\[
 [z^n](1-z^2)^{-p}(w+z)^D,\qquad D\le2p,
\]
has only imaginary-axis zeros by a terminating hypergeometric
specialization of Mart\'inez-Finkelshtein, Morales and
Perales~\cite[Proposition~4.15(iv)]{MMP2024}. The corresponding
coefficient functional preserves joint half-plane stability by the
symbol theorem of Borcea and Br\"and\'en~\cite[Theorem~3.1]{BB2009}.
We give the parameter substitution explicitly. These scalar facts
alone do not establish the stability of the mixed kernel required
for the tree slices. Its three entries have different coefficient
indices and different exponents $p$, and their interaction must be
controlled. The proof below establishes the required mixed
inequality and retains the source correlation through the final
coefficient extraction. The Meixner--Pollaczek generating function
used in this argument is classical~\cite[\S18.23]{DLMF}; parameter-shift
interlacing for this family is also part of the existing
literature~\cite{JJ2026}.

Section~\ref{sec:functionals} gives the coefficient-functional and
contiguous-pair lemmas. Section~\ref{sec:kernels} proves the mixed-kernel
theorem in two overlapping ranges. We then return to trees in
Section~\ref{sec:sources}, derive the exact correlated source, and
apply the kernel theorem to its complete algebraic symbol in
Section~\ref{sec:assembly}. The zero-count branch is treated at the
end of that section.

We work with the open right half-plane
$\RHP=\{z\in\CC:\Rea z>0\}$. A nonzero polynomial in several
variables is called stable if it is nonvanishing when all its
variables belong to $\RHP$. We distinguish a stable polynomial from
the zero polynomial, writing ``stable or zero'' when both are
permitted. Coefficient extraction with a negative index is zero.
Throughout, $\binom{r}{k}=0$ if $r,k$ are nonnegative integers with
$k>r$. All formal power series are expanded at the origin.

\section{Finite coefficient functionals and contiguous pairs}\label{sec:functionals}

We use the stability convention of Section~\ref{sec:introduction}.
A locally uniform limit of stable polynomials is nonvanishing or
identically zero, by Hurwitz's theorem. In particular, a coefficientwise
limit within a fixed degree bound is stable or zero. This closure fact
justifies specializations to the boundary of $\RHP$ below.
A rational function is called
\emph{positive real} if it is analytic on $\RHP$ and has positive real
part there.

For $p>0$ and an integer $n$, define
\begin{equation}\label{eq:functional}
 L_{n,p}f=[z^n](1-z^2)^{-p}f(z),\qquad L_{n,p}=0\quad(n<0).
\end{equation}
The coefficient extraction is formal. In particular, we do not apply a
zero-free assertion to the weight $(1-z^2)^{-p}$.
The following fact is a consequence of existing results on
hypergeometric polynomials and stability preservers. We include the
parameter reduction because both the degree bound and arbitrarily large
extraction orders will be needed.

\begin{lemma}\label{lem:functional}
Let $p>0$, $n\geq0$, and $0\leq D\leq2p$, where $n,D$ are integers.
On polynomials of degree at most $D$ in $z$, the map $L_{n,p}$ preserves
joint stability, or gives zero, with every other variable retained.
Its scalar symbol
\begin{equation}\label{eq:scalar-symbol}
 A_{n,p,D}(w)=L_{n,p}(z+w)^D
\end{equation}
is either zero or has all its zeros on the imaginary axis.
\end{lemma}

\begin{proof}
Write $n=2N+\epsilon$, $\epsilon\in\{0,1\}$. If $D<\epsilon$ the
symbol is zero. Otherwise set $\ell=\lfloor(D-\epsilon)/2\rfloor$ and
$k=\min(N,\ell)$. Binomial expansion gives
\begin{align}\label{eq:finite-hypergeometric}
 A_{n,p,D}(w)
 &=\sum_{j=0}^{k}\binom D{2j+\epsilon}
       \frac{(p)_{N-j}}{(N-j)!}w^{D-2j-\epsilon}\\
 &=\binom D\epsilon\frac{(p)_N}{N!}w^{D-\epsilon}
 {}_3F_2\!\left(\begin{matrix}
 (\epsilon-D)/2,(\epsilon+1-D)/2,-N\\
 \epsilon+1/2,1-p-N
 \end{matrix};w^{-2}\right).\notag
\end{align}
Here $(a)_0=1$, $(a)_j=a(a+1)\cdots(a+j-1)$ for $j\ge1$, and the hypergeometric expression
means the finite sum through $j=k$. Its denominators do not vanish in
that range. The identity follows, for instance, from
\[
 \frac{\binom D{2j+\epsilon}}{\binom D\epsilon}
 =\frac{((\epsilon-D)/2)_j((\epsilon+1-D)/2)_j}
        {(\epsilon+1/2)_j j!},\qquad
 \frac{(p)_{N-j}/(N-j)!}{(p)_N/N!}
 =\frac{(-N)_j}{(1-p-N)_j}.
\]
If $k=0$ there is nothing to prove. For $k\geq1$ we apply
\cite[Proposition~4.15(iv)]{MMP2024}: the degree-$k$ terminating
${}_3F_2(-k,a_1,a_2;b_1,b_2;X)$ has negative real zeros if
\[
 a_1,a_2<-k+1,\qquad b_1>0,\qquad
 b_2<\min(a_1,a_2)-k+2.
\]
The nonzero normalization used in that proposition does not affect
zeros. If $N\leq\ell$, choose $-N=-k$ as the terminating parameter.
The other two numerator parameters satisfy the displayed bounds, and
the last inequality is equivalent to
$p>(D-\epsilon)/2-1$, which follows from $D\leq2p$.
If $\ell<N$, choose the numerator $-\ell=-k$ from the half-integer
pair. The remaining parameters are $-N$ and either
$-\ell+1/2$ or $-\ell-1/2$. Their minimum is $-N$ and the last
inequality becomes $p>\ell-1$, again a consequence of $D\leq2p$.
In both cases $b_2=1-p-N<-k+1$, so no denominator pole occurs through
degree $k$. The finite polynomial in $X=w^{-2}$ has nonpositive roots;
its constant term $1$ excludes zero, so all its roots are strictly
negative. Equation~\eqref{eq:finite-hypergeometric} puts all the
nonzero roots in $w$ on the imaginary axis; the remaining roots are at
zero.

To obtain the joint assertion, let $x_1,\ldots,x_r$ be the retained
variables and bound their degrees by $E_1,\ldots,E_r$. The finite
algebraic symbol of $L_{n,p}$ tensored with their identity operator is
\[
 A_{n,p,D}(w)\prod_{j=1}^r(x_j+y_j)^{E_j}.
\]
It is stable when nonzero. The half-plane symbol theorem
\cite[Theorem~3.1]{BB2009} therefore proves the assertion. If the scalar
symbol vanishes, the functional vanishes on this degree space. For
$D=0$ this also follows directly: even $n$ gives a positive scalar
multiple of the identity on the retained variables and odd $n$ gives
zero.
\end{proof}

We shall repeatedly use the following orientation of contiguous pairs.

\begin{lemma}\label{lem:pairs}
Let $p>0$, $D\geq1$, $n\geq1$, and $D+1\leq2p$. Put
\[
 A=L_{n,p}(z+w)^D,\qquad
 B=L_{n,p+1}(z+w)^D,\qquad
 C=L_{n-1,p+1}(z+w)^D.
\]
Then $A/C$ and $B/C$ are positive real on $\RHP$.
Moreover, the operator
\begin{equation}\label{eq:cross-pair-operator}
 P_0(z)+yP_1(z)\longmapsto
 L_{n,p}P_0+L_{n-1,p+1}P_1
\end{equation}
preserves joint stability or zero on $\deg_zP\leq D$, $\deg_yP\leq1$.
The same is true of the same-weight operator
\[
 P_0(z)+yP_1(z)\longmapsto
 L_{n,p+1}P_0+L_{n-1,p+1}P_1.
\]
The two operator assertions also hold for $n=0$ or $D=0$ by direct
evaluation; no ratio with a zero denominator is asserted in those cases.
\end{lemma}

\begin{proof}
The same-weight assertion follows from Lemma~\ref{lem:functional}
applied to $(z+w)^D(z+y)$ at weight $p+1$: its image is $C+yB$.
Consequently $C/B$ has nonnegative real part; its reciprocal $B/C$
does also. Neither is a purely imaginary constant, as is seen at real
$w>0$, so the real part is strictly positive.

For the cross-weight assertion set
\[
 M=D+1,\quad \alpha=2p+n-D-1>0,\quad
 T=L_{n,p}(z+w)^M,\quad \theta=w\partial_w.
\]
Coefficient comparison gives
\begin{equation}\label{eq:cross-symbol-identities}
 A=T'/M,\qquad C=\frac{(M-\theta)(\theta+\alpha)T}{2pM}.
\end{equation}
For clarity, the term of $T$ with input exponent $j$ has output
exponent $\nu=M-j$. Passing to $C$ multiplies its coefficient by
$j/M$ and by $(p+(n-j)/2)/p$, whose product is
$(M-\nu)(\nu+\alpha)/(2pM)$. This proves the second identity,
including the vanishing $j=0$ term.

By Lemma~\ref{lem:functional}, $T$ has imaginary zeros and parity
$N=M-(n\bmod2)$. Temporarily split repeated imaginary zeros in symmetric
pairs, preserving parity, degree, and positive leading coefficient.
Write $t(x)=i^{-N}T(ix)$ and
\[
 Q(x)=(M-\theta)(\theta+\alpha)t(x)
     =M\alpha t+(M-\alpha-1)xt'-x^2t''.
\]
At any zero $\xi$ of $t'$, the simple-root Laguerre inequality gives
$t(\xi)t''(\xi)<0$, and hence
\begin{equation}\label{eq:cross-critical-sign}
 Q(\xi)/t(\xi)=M\alpha-\xi^2t''(\xi)/t(\xi)>0.
\end{equation}
If $n$ is even, $N=M$, the leading term of $Q$ cancels and
$\deg Q\leq N-2$. The alternating signs in
\eqref{eq:cross-critical-sign} give one root in every gap between the
$N-1$ roots of $t'$. Thus $\deg Q=N-2$ and $Q$ interlaces $t'$.
If $n$ is odd, $N=M-1$ and $Q$ has degree $N$, with leading
coefficient $(N+\alpha)$ times that of $t$. The same signs give the
internal roots and one in each outer gap; $t'$ interlaces $Q$.
When $N=1$, $t'$ is constant and $Q$ is linear, so this last assertion
is interpreted directly. These arguments also include $N=2$ and
constant $Q$.

Rotate back in \eqref{eq:cross-symbol-identities}. The imaginary
interlacing and the positive leading coefficients show, by partial
fractions, that
\begin{equation}\label{eq:foster}
 \frac AC=\frac{b_0}{w}+b_1w+
       \sum_j\frac{2d_jw}{w^2+\tau_j^2},
 \qquad b_0,b_1,d_j\geq0,\quad \tau_j>0.
\end{equation}
One can check the sign at each pole on the real rotation: a
higher-degree numerator has negative real-axis residues and the
rotation changes that sign; a lower-degree numerator has positive
residues and no sign change. Every nonzero summand in
\eqref{eq:foster} has positive real part on $\RHP$. Passing to the
original repeated-root polynomial is legitimate locally uniformly,
because $C$ has no zeros in $\RHP$. The limit has nonnegative real
part and takes a positive value at real $w>0$; the strong minimum
principle makes that real part strictly positive.

Finally, the finite symbol of \eqref{eq:cross-pair-operator} is
$vA+C$. It cannot vanish for $v,w\in\RHP$: a product of two numbers
in $\RHP$ cannot be negative real. The finite-box symbol theorem
\cite[Theorem~3.1]{BB2009}, with identity factors for all retained
variables, proves the operator assertion. The same argument applies to
the same-weight pair. For $n=0$ the second functional vanishes; for
$D=0$ parity leaves at most one nonzero scalar weight. These are direct
evaluation cases.
\end{proof}

\section{The finite three-kernel theorem}\label{sec:kernels}

We retain the notation $A,B,C$ of Lemma~\ref{lem:pairs}, and put
\begin{equation}\label{eq:three-kernel}
 H_{n,p,D}(w,t,u)=tA(w)+C(w)+u\bigl(B(w)+tC(w)\bigr).
\end{equation}
The two ranges are proved by different mechanisms: a
Meixner--Pollaczek transfer for small extraction orders and angular
inequalities for large extraction orders. In the parametrization of
the final assertion, the ranges overlap, so together they cover every
coefficient index.

\begin{theorem}\label{thm:kernel}
Let $p,D$ be positive integers, $D+1\leq2p$, and $n\geq0$.
The polynomial $H_{n,p,D}$ is stable in each of the ranges
\begin{equation}\label{eq:kernel-ranges}
 n\leq2p-D+1,\qquad\text{or}\qquad
 n\geq\max(2,D+1-p).
\end{equation}
In particular, if $D=p+m-1$ and $1\leq m\leq p/2$ is an integer,
then $H_{n,p,D}$ is stable for every $n\geq0$.
\end{theorem}

\subsection{A real-axis criterion}
A real-axis inequality will be used to prove stability of the mixed
kernel. We first isolate this criterion before treating the two ranges.
Let $n\geq1$, $\epsilon=n\bmod2$, and $N=D-\epsilon$. Define real
polynomials
\begin{equation}\label{eq:real-rotations}
 a(x)=i^{-N}A(ix),\quad b(x)=i^{-N}B(ix),\quad
 c(x)=i^{-(N-1)}C(ix),\qquad \Delta(x)=a(x)b(x)+c(x)^2.
\end{equation}
The notation specifies phases even when $N=0$.

\begin{lemma}\label{lem:turan-bridge}
Under the hypotheses of Lemma~\ref{lem:pairs}, the polynomial
$H_{n,p,D}$ is stable if and only if $\Delta(x)\geq0$ for every
$x\in\RR$.
\end{lemma}

\begin{proof}
Set $\alpha=A/C$, $\beta=B/C$; both are positive real. For fixed
$t\in\RHP$ the rational function
\[
 F_t(w)=\frac{t\alpha(w)+1}{t+\beta(w)}
\]
is analytic in $\RHP$, and a zero of $H$ would require $u=-F_t(w)$.
At a regular imaginary-axis point write
$\alpha(ix)=i\alpha_0(x)$, $\beta(ix)=i\beta_0(x)$, where
$\alpha_0=a/c$, $\beta_0=b/c$. Direct calculation gives
\begin{equation}\label{eq:boundary-fraction}
 \Rea F_t(ix)=
 \frac{\Rea t\,[1+\alpha_0(x)\beta_0(x)]}{|t+i\beta_0(x)|^2}.
\end{equation}
Thus a negative value of $\Delta$ gives a negative boundary value at
a regular nearby point, then a negative value in $\RHP$ by
continuity, and a zero of $H$ with $u\in\RHP$.

For sufficiency we justify the boundary argument at every pole.
A real odd rational positive-real function has simple imaginary-axis
poles with nonnegative real residues. This follows either from
\eqref{eq:foster} or by approaching a pole from all angles inside
$\RHP$. At $w_0=ix_0$ write the principal parts of $\alpha,\beta$
as $r/(w-w_0),s/(w-w_0)$ with $r,s\geq0$.
If $s>0$, the singularity of $F_t$ is removable, with limit
$(r/s)t$. If $r=s=0$, the denominator is nonzero at $w_0$.
In the only remaining case $r>0,s=0$, write
$\beta(w_0)=i\beta_0$. Since
$\alpha_0(x)=-r/(x-x_0)+O(1)$, the inequality
$1+\alpha_0\beta_0(x)\geq0$ on both sides forces $\beta_0=0$.
The residue of $F_t$ is then $r$, a nonnegative real number.
Subtract all these principal parts $r/(w-w_0)$. The resulting rational
function has nonnegative boundary real part and extends continuously
across every finite boundary point. Each subtracted principal part
itself has positive real part in $\RHP$ and zero real part on its
regular boundary.

The behavior at infinity is also explicit. For $n=2k$, $k\geq1$,
coefficient comparison gives
\[
 \alpha(w)\sim\frac{p}{Dk}w,\quad
 \beta(w)\sim\frac{p+k}{Dk}w,\quad
 F_t(\infty)=\frac{pt}{p+k}.
\]
For $n=2k+1$ the corresponding formulas are
\[
 \alpha(w)\sim\frac{Dp}{p+k}w^{-1},\quad
 \beta(w)\sim Dw^{-1},\quad F_t(\infty)=t^{-1}.
\]
Both limits have positive real part. Subtracting the finite boundary
principal parts does not alter them. The harmonic minimum principle
on the compactified half-plane proves nonnegative real part for the
remaining function. Restoring the principal parts preserves that
inequality, and the strong minimum principle, together with the
positive limit at infinity, makes it strict. Therefore $u=-F_t(w)$
cannot belong to $\RHP$. Repeated polynomial factors have caused no
difficulty: only the reduced rational functions were used.
\end{proof}

\subsection{Small extraction orders: a Meixner--Pollaczek transfer}
Define polynomials $M_j^q$ by
\begin{equation}\label{eq:meixner-generating}
 \sum_{j\geq0}M_j^q(s)z^j
 =(1-z^2)^{-q/2}\exp(s\operatorname{arctanh}z),\qquad M_j^q=0\ (j<0).
\end{equation}
They are a classical Meixner--Pollaczek normalization:
\[
 M_j^q(s)=i^jP_j^{(q/2)}(s/(2i);\pi/2);
\]
see \cite[Eq.~18.23.7]{DLMF}. The parameter shift by $2$ is the usual
shift by $1$ of the Meixner--Pollaczek parameter; related interlacing
results are discussed in \cite{JJ2026}. We give the estimates needed
for the present three-term combination.

\begin{lemma}\label{lem:mother}
For an integer $n\geq0$ and a real $q\geq n-1$, put
$A_0=M_n^q$, $B_0=M_n^{q+2}$, $C_0=M_{n-1}^{q+2}$.
Then $tA_0+C_0+u(B_0+tC_0)$ is stable in $s,t,u$.
\end{lemma}

\begin{proof}
For $n=0$ the polynomial is $t+u$. For $n=1$ it is
$s(t+u)+1+tu$, and
\[
 \Rea\frac{1+tu}{t+u}
 =\frac{\Rea t(1+|u|^2)+\Rea u(1+|t|^2)}{|t+u|^2}>0.
\]
Suppose $n\geq2$, so $q\geq1$. Differentiating
\eqref{eq:meixner-generating} and shifting its parameter gives
\begin{equation}\label{eq:mother-contiguity}
 nB_0=sC_0+(q+n)M_{n-2}^{q+2},\qquad
 A_0=\frac{qB_0+sC_0}{q+n}.
\end{equation}
The monic rotated sequence $J_j(x)=j!i^{-j}M_j^{q+2}(ix)$ satisfies
\[
 J_0=1,\quad J_1=x,\quad
 J_j=xJ_{j-1}-(j-1)(q+j)J_{j-2}.
\]
Its Jacobi matrix has off-diagonal entries
$\sqrt{j(q+j+1)}$, $1\leq j<n$. The positive recurrence proves
simple real zeros and strict interlacing of $J_n,J_{n-1}$.
The unrotated recurrence also gives a continued fraction built from
positive multiples of $s$ and reciprocals of positive-real functions.
Hence $B_0/C_0$ is positive real. Equation~\eqref{eq:mother-contiguity}
then proves the same for $A_0/C_0$.

Every row sum of the $J_n$ matrix is strictly less than
$2\sqrt{(n-1)(q+n)}$, since its largest off-diagonal entry cannot occur
twice in a row. Thus all zeros of $J_n$ and its principal
$J_{n-1}$ matrix lie strictly within
\[
 |x|<2\sqrt{(n-1)(q+n)}\leq L_0:=2\sqrt{q(q+n)}.
\]
With rotations $a_0=i^{-n}A_0(ix)$,
$b_0=i^{-n}B_0(ix)$, $c_0=i^{-(n-1)}C_0(ix)$,
\eqref{eq:mother-contiguity} gives
\[
 a_0b_0+c_0^2
 =\frac{qb_0^2+xb_0c_0+(q+n)c_0^2}{q+n}.
\]
The quadratic form is positive definite for $|x|<L_0$.
At and beyond $L_0$, the zero enclosure and the degree parities give
$xb_0c_0>0$. The consecutive polynomials $J_n$ and $J_{n-1}$ have no
common zero, so the
displayed expression is strictly positive everywhere, including the
endpoints $\pm L_0$.

The scalar argument of Lemma~\ref{lem:turan-bridge} now applies.
More explicitly, $(tA_0/C_0+1)/(t+B_0/C_0)$ has positive boundary
real part by the displayed quadratic form. At a zero of $C_0$, its
singularity is removable with value $qt/(q+n)$ by
\eqref{eq:mother-contiguity}; at infinity its limit is $t$.
The minimum principle proves positivity in $\RHP$ and completes the
proof. The strict row-sum estimate also covers $q=n-1$.
\end{proof}

To prove the small-index range, we transfer the stable
Meixner--Pollaczek combination of Lemma~\ref{lem:mother} to the
finite kernel. The transfer is given by the following differential
operator. For $D\geq1$ let
\begin{equation}\label{eq:finite-transfer}
 \mathcal D_D=(1-w^2)\partial_w+Dw,\qquad
 \Psi_Df=f(\mathcal D_D)w^D.
\end{equation}
This finite transfer preserves stability with other variables retained.
Indeed, fix those variables in $\RHP$ and factor
$f(s)=c\prod_j(s+\zeta_j)$, $\Rea\zeta_j\geq0$.
If a stable polynomial $g$ of degree $k\leq D$ has roots $-a_j$, then
\begin{equation}\label{eq:transfer-log-derivative}
 \frac{\mathcal D_Dg}{g}
 =\sum_{j=1}^k\frac{1+a_jw}{w+a_j}+(D-k)w,
\end{equation}
and
\[
 \Rea\frac{1+aw}{w+a}
 =\frac{\Rea w(1+|a|^2)+\Rea a(1+|w|^2)}{|w+a|^2}>0.
\]
For $k=0$ the term $Dw$ is strict. Thus every
$\mathcal D_D+\zeta_j$ maps $g$ to a nonzero stable polynomial.
The top coefficient cancels at $k=D$; otherwise the degree increases
by at most one. All intermediate degrees therefore remain at most
$D$. This proves the joint assertion pointwise in the retained
variables.
The exact flow identity is
\[
 e^{\operatorname{arctanh}(z)\mathcal D_D}w^D
 =\frac{(w+z)^D}{(1-z^2)^{D/2}}.
\]
It follows, by \eqref{eq:meixner-generating}, that
\begin{equation}\label{eq:transfer-coefficients}
 \Psi_DM_j^q=[z^j](1-z^2)^{-(q+D)/2}(w+z)^D.
\end{equation}
Apply $\Psi_D$ to Lemma~\ref{lem:mother} with $q=2p-D$.
Equation~\eqref{eq:transfer-coefficients} gives exactly
$H_{n,p,D}$, proving the first range of
\eqref{eq:kernel-ranges}.

\subsection{Large extraction orders: angular inequalities}
We now prove the second range of \eqref{eq:kernel-ranges}.
Assume $n\geq2$ and introduce
\begin{equation}\label{eq:barrier-parameters}
 M=2p,\quad L=D+1,\quad e=M-L\geq0,\quad
 h=n+e,\quad g=1+x^2.
\end{equation}
The lower bound $n\geq D+1-p$ is precisely $h\geq p=M/2$.
The real rotations in \eqref{eq:real-rotations} satisfy
\begin{align}\label{eq:barrier-ode}
 xa'&=Mb-(h+1)a,\notag\\
 gb'&=-(h+1)a/x+(M/x+Dx)b+Dc,\\
 gc'&=-(h+1)a+(e+1)b+Dxc.\notag
\end{align}
These identities follow coefficientwise from
\[
 MB=(M+n-D)A+wA',\quad C'=DB-wB',\quad B'-A'=DC-wC'.
\]
The system \eqref{eq:barrier-ode} is analytic on every neighborhood of
$x>0$.

We first establish two inequalities for its particular polynomial
solution. Put
\begin{equation}\label{eq:UV}
 U=M(xb-c)-Lxa,\qquad V=M(b+xc)-ea.
\end{equation}
For $T_j=L_{j,p}(z+w)^L$, write
$t_j(x)=i^{-(L-(j\bmod2))}T_j(ix)$. Coefficient comparison gives
\begin{equation}\label{eq:angular-coefficients}
 t_n=U/h,\quad t_n'=La,\quad
 t_{n+1}=(-1)^\epsilon V/(n+1),\quad
 V'=L(a'+Mc).
\end{equation}
For example, the first identity before rotation is
$(n+e)T_n=M(wB+C)-LwA$; the second is differentiation.
The last two identities follow by the same coefficient comparison.
Their possible constant term is checked at $w=0$: for
$j=(n-D)/2\geq0$ it reduces to
$M(p+1)_j/j!-e(p)_j/j!=(n+1)(p)_j/j!$; otherwise it vanishes
by support or parity.

Define angular functions by
\begin{equation}\label{eq:angular-generating}
 \sum_{j\geq0}F_j(\theta)z^j
 =(1+z^2)^{-e/2}\cos(\theta+\arctan z)^L
 =\frac{(\cos\theta-z\sin\theta)^L}{(1+z^2)^p}.
\end{equation}
The polynomials $P_j^{(e)}$ determined by
\[
 P_0^{(e)}=1,\quad P_1^{(e)}=s,\quad
 P_{j+1}^{(e)}=sP_j^{(e)}-j(j+e-1)P_{j-1}^{(e)}
\]
satisfy $F_j=P_j^{(e)}(\partial_\theta)\cos^L\theta/j!$.
For $e>0$ the positive three-term recurrence proves that consecutive
$P_j^{(e)}$ interlace and every real pencil they span is real-rooted.
For $e=0$, each $P_j^{(0)}$, $j\geq1$, has a factor $s$; after
removing it the recurrence has positive coefficients, so the same
weak interlacing assertion holds, including the common zero.

The differential and limiting step depends on the orientation of the
Wronskian, which we now make explicit. If $f$ is real-rooted and $r$ is real-rooted,
then $r(\partial)f$ is real-rooted or zero: factor $r$ into real
first-order factors and apply Rolle's theorem or the logarithmic
derivative at each step. Applying this to every pencil in
$P_j^{(e)},P_{j+1}^{(e)}$ shows that the two resulting polynomials
interlace. For a polynomial $f$ of sufficiently large degree, the sign
of their Wronskian is determined by their leading terms, which come
from the \emph{lowest} operator terms. For $e>0$, $P_{2k}^{(e)}$ has
constant term of sign $(-1)^k$, and $P_{2k+1}^{(e)}$ has linear term
of that sign. Hence the Wronskian in the order
$(P_j(\partial)f)'P_{j+1}(\partial)f-
 P_j(\partial)f(P_{j+1}(\partial)f)'$ is nonnegative.
For $e=0$, an odd $P_{2k+1}^{(0)}$ has lowest degree one and sign
$(-1)^k$, while $P_{2k+2}^{(0)}$ has lowest degree two with the same
sign. An even $P_{2k}^{(0)}$, $k\geq1$, has lowest degree two with
sign $(-1)^{k-1}$, followed by a linear lowest term of sign $(-1)^k$
in $P_{2k+1}^{(0)}$. These give the same Wronskian orientation;
$j=0$ is the ordinary Laguerre inequality.

The canonical product for $\cos\theta$ is a locally uniform limit of
real-rooted polynomials. Applying the preceding facts to their
$L$th powers and passing to derivatives proves that each $F_j$ is a
real entire function in the Laguerre--P\'olya class and that
\begin{equation}\label{eq:angular-W}
 W_j:=F_j'F_{j+1}-F_jF_{j+1}'\geq0.
\end{equation}
None is identically zero: its extreme Fourier coefficient is multiplied
by $P_j^{(e)}(iL)$, which cannot vanish because that polynomial has
only real zeros and $L>0$. Differentiating
\eqref{eq:angular-generating} gives
\[
 F_n'=(n+1)F_{n+1}+(h-1)F_{n-1},
\]
and therefore
\begin{equation}\label{eq:angular-laguerre}
 (n+1)W_n=F_n'^2-F_nF_n''+(h-1)W_{n-1}.
\end{equation}
Both terms on the right are nonnegative, the first by the Laguerre
inequality, itself a limit of the elementary polynomial inequality.

Set $x=-\cot\theta$. The exact phase is
\[
 F_n(\theta)=(-1)^{L+\lfloor n/2\rfloor}
                 \sin^L\theta\,t_n(x),\qquad dx/d\theta=g.
\]
Together with the $(-1)^\epsilon$ in
\eqref{eq:angular-coefficients}, this gives the same common phase for
the real factors $U/h$ and $V/(n+1)$. Define
\begin{align}\label{eq:SQ}
 S&=haV-U(a'+Mc),\notag\\
 E&=h^2gLa^2-hgUa'-2hxUa+U^2,\qquad Q=hS-E.
\end{align}
Direct differentiation, retaining that common phase, gives
\[
 \frac{W_n}{\sin^{2L}\theta\,g}
 =\frac{LS}{h(n+1)},\qquad
 \frac{F_n'^2-F_nF_n''}{\sin^{2L}\theta\,g}
 =\frac{LE}{h^2}.
\]
Consequently \eqref{eq:angular-W} and
\eqref{eq:angular-laguerre} imply
\begin{equation}\label{eq:SQ-positive}
 S\geq0,\qquad Q\geq0\qquad(x\in\RR).
\end{equation}
The values omitted by $\sin\theta=0$ are immaterial to the polynomial
identities, or follow by continuity. Substituting the first equation
of \eqref{eq:barrier-ode} into $Q$ simplifies it to
\begin{equation}\label{eq:Q-expanded}
 \begin{split}
 Q={}&Mh^2g\,ab+M^2(h-1)(xb-c)^2
    -Mx\mathcal A\,a(xb-c)\\
 &-[Mh^2+L(h+L)x^2]a^2,\qquad
 \mathcal A=2h^2+L(h-2)-h.
 \end{split}
\end{equation}
All these identities are polynomial identities after the displayed
ODE substitutions; in particular the $x^2a^2$ coefficient retains
$L(h+L)$.

\subsection{A sign relation and the first-zero argument}
The ratios $a/c$ and $b/c$ are nonconstant real rational Pick
functions: they map the upper half-plane into itself. This is the
rotation of Lemma~\ref{lem:pairs}. Such a function has simple real
poles with negative residues and has strictly positive derivative at
regular real points unless it is constant. The same statements apply
to its negative reciprocal.

There are no common positive zeros of $a,c$ or of $b,c$. Indeed, at
$a=c=0$, \eqref{eq:SQ} and \eqref{eq:barrier-ode} give
$S=-M^2b^2$, so $b=0$. At $b=c=0$,
\eqref{eq:Q-expanded} gives
$Q=-[Mh^2+L(h+L)x^2]a^2$, so $a=0$. Either conclusion contradicts
uniqueness for the analytic linear system
\eqref{eq:barrier-ode}, since its polynomial solution is not zero.
The Pick properties and their negative reciprocals now show that all
positive zeros of $a,b,c$ are simple.

Remove the complete power at zero and write $a=x^jP(x^2)$.
All zeros $\lambda_1<\cdots<\lambda_r$ of $P$ are positive and
simple. The first equation of \eqref{eq:barrier-ode} gives
\[
 b=\frac{x^j}{M}\bigl((h+1+j)P(y)+2yP'(y)\bigr),\qquad y=x^2.
\]
The ratio of the bracket to $P$ is
$(h+1+j)+2\sum_i y/(y-\lambda_i)$, strictly decreasing between its
poles. Its positive zeros $q_i$ satisfy
\[
 0=q_0<q_1<\lambda_1<q_2<\lambda_2<\cdots<q_r<\lambda_r,
\]
where only $0<q_1<\lambda_1$ is intended at the first interval.
Thus $ab<0$ exactly when $\sqrt{q_i}<x<\sqrt{\lambda_i}$.
There is no zero of $c$ inside such an interval: the negative residues
of $a/c$ and $b/c$ at such a pole would force $a,b$ to have the same
sign. At its right endpoint, $a=0$, the first ODE gives $Mb=xa'$.
The Pick derivative of $a/c$ gives $a'c>0$, so $bc>0$ there and
throughout the interval. We have proved the specific source order
\begin{equation}\label{eq:source-order}
 ab<0\quad\Longrightarrow\quad bc>0\qquad(x>0).
\end{equation}
If $P$ is constant, there are no such intervals and the implication
is vacuous.

Suppose now that $\Delta=c^2+ab$ vanishes at $x>0$.
The common-zero exclusions show $c\ne0$. By
\eqref{eq:source-order}, division of the state by its nonzero value of
$b$ puts it in the form
\begin{equation}\label{eq:null-state}
 b=1,\qquad a=-r^2,\qquad c=r,\qquad r>0.
\end{equation}
This is a constant rescaling at the point under consideration; every
quadratic inequality and the derivative of $\Delta$ are multiplied
by its positive square. At this state
\[
 V=M(1+xr)+er^2>0,\qquad
 a'+Mc=[M+(h+1)r^2]/x+Mr>0.
\]
The inequality $S\geq0$ forces $U<0$, hence
\begin{equation}\label{eq:null-x-bound}
 x<\frac{r}{1+(L/M)r^2}<r.
\end{equation}
Since $h\geq2$, $\mathcal A>0$. In
\eqref{eq:Q-expanded} the cross term is strictly negative at
\eqref{eq:null-state}. Dropping only additional nonpositive terms
from $Q\geq0$ gives
\[
 M(h-1)(r-x)^2>h^2r^2(1+r^2).
\]
Write $R=r^2$ and $v=x/r$. Since $M\leq2h$, this implies
\begin{equation}\label{eq:null-quantitative}
 0<R<1,\qquad
 0<v<1-\sqrt{(1+R)/2}\leq(1-R)/2.
\end{equation}
The last inequality follows by squaring
$\sqrt{(1+R)/2}\geq(1+R)/2$ for $0<R<1$.

Finally the ODE gives the following exact derivative at the normalized
null state:
\begin{align}\label{eq:null-derivative}
 xg\Delta'={}&M\bigl((1+R)x^2-r^3x+1-R\bigr)\notag\\
 &+n\bigl(-R^2+2r^3x+Rx^2+R\bigr)\\
 &+(e+1)\bigl(-R^2+3r^3x+R+2rx\bigr).\notag
\end{align}
The last two brackets are strictly positive by $0<R<1$.
For the first, \eqref{eq:null-quantitative} yields
$r^3x=R^2v<R^2(1-R)/2$, so it exceeds
$(1-R)(1-R^2/2)>0$. Therefore every hypothetical positive zero of
$\Delta$ has $\Delta'>0$.
On the other hand, the lowest nonzero terms of $a,b$ have the same
sign: $A,B$ have identical positive coefficient support and were
rotated by the same phase. Hence $\Delta>0$ sufficiently near zero on
the right. Its first positive zero, if one existed, would have
derivative at most zero. This contradiction proves $\Delta>0$ for
$x>0$. The polynomial is even, and continuity gives
$\Delta\geq0$ also at $x=0$. Lemma~\ref{lem:turan-bridge} proves the
second range of \eqref{eq:kernel-ranges}.

\begin{proof}[Completion of Theorem~\ref{thm:kernel}]
The two range arguments cover $n\geq2$ as stated. At $n=0$,
$H=w^D(t+u)$. At $n=1$,
\[
 A=B=Dw^{D-1},\quad C=w^D,\quad
 \Delta=x^{2D-2}(D^2+x^2)\geq0,
\]
so the same bridge applies. If a degree-zero endpoint is required,
even $n$ gives $H=tA+uB$ with positive scalar $A,B$, while odd $n$
gives $H=C(1+ut)$ with $C>0$; both are stable.
For $D=p+m-1$, the small-index bound is $n\leq p-m+2$, and the
large-index bound is $n\geq\max(2,m)$. Because $m\leq p/2$, these
integer intervals overlap. This proves the all-index assertion.
\end{proof}

\section{Trees, forests, and the correlated source}\label{sec:sources}

We first derive the coefficient identity that connects the tree
statistics to the finite kernel. All series in this section are formal
power series; the weights $(1-z^2)^{-p}$ will only be used for
coefficient extraction.

\subsection{The generating function and a single label}
Let $u,v,w$ mark, respectively, even-degree vertices at even levels,
even-degree vertices at odd levels, and odd-degree vertices. The
single-label series are the unique solution
\begin{equation}\label{eq:quadratic-resolvent}
 U=u+tVW,\qquad V=v+tUW,\qquad W=w+tUV
\end{equation}
with constant terms $u,v,w$. We recall why these series give the
required model. This is the specialization of the four-statistic
construction of Lin and Ma~\cite[Section~3.2]{LM2025}. If $U$ and $V$
are the series for an even-level and an odd-level root, the ordered
sequence of its children gives
\[
 U=\frac{u+twV}{1-t^2V^2},\qquad
 V=\frac{v+twU}{1-t^2U^2}.
\]
The even number of children includes zero, so a leaf contributes $u$
or $v$, as required. Setting $W=w+tUV$ turns these two equations into
\eqref{eq:quadratic-resolvent}. The series replacing the weight of an
odd-degree vertex at an even level is
\[
 \frac{w+tuV}{1-t^2V^2}=w+tUV=W;
\]
the odd-level expression is the same. This verifies all three
replacement weights, rather than only the two even-degree weights.

Delete all vertices with label $2$ from a two-label tree. The remaining
tree has labels $0,1^a$. At every retained vertex, the deleted branches
form a final ordered block of children: the sibling condition is what
makes the block final. The path condition ensures that each deleted
branch contains only label $2$. Conversely these blocks can be
attached uniquely. The resulting two-label series is therefore
\begin{equation}\label{eq:two-label-composition}
 [s^a t^b]U_s(U_t,V_t,W_t),
\end{equation}
where $U_s$ solves \eqref{eq:quadratic-resolvent} in $s$. Thus
\eqref{eq:two-label-composition} is the original tree enumerator,
including the root weight. The generating function itself and the
maximal-label attachment construction are due to Lin and Ma; the
coefficient reduction below is needed to retain its correlated weights.

Write $a=2A+\alpha$, with $\alpha\in\{0,1\}$. Define
\begin{equation}\label{eq:side-source}
\begin{array}{c|cc}
 &P(x)&f(x)\\ \hline
 \alpha=0&2T_A(1+x/2)&2P'(x)/a\\[2pt]
 \alpha=1&U_A(1+x/2)+U_{A-1}(1+x/2)&(P(x)+2xP'(x))/a.
\end{array}
\end{equation}
Here $T_A,U_A$ are Chebyshev polynomials and $U_{-1}=0$. The even
case has $A\ge1$. When $a=1$, both $P$ and $f$ are $1$. In general
$\deg P=A$, $\deg f=A+\alpha-1$, and all their coefficients through
these degrees are positive. Their nonconstant zeros are strictly
negative. These assertions follow either from the trigonometric
formulas for Chebyshev polynomials or from the following coefficients,
where $f_h=[x^h]f(x)$ and $P_j=[x^j]P(x)$:
\begin{equation}\label{eq:source-coefficients}
\begin{array}{c|cc}
 &f_h&P_j/a\\ \hline
 \alpha=0&\displaystyle\binom{A+h}{A-h-1}
 &\displaystyle\frac{(A+j-1)!}{(A-j)!(2j)!}\\[5pt]
 \alpha=1&\displaystyle\binom{A+h}{A-h}
 &\displaystyle\frac{(A+j)!}{(A-j)!(2j+1)!}.
\end{array}
\end{equation}
The roots of $P$ are affine images of the appropriate cosine nodes;
those of $f$ follow from $U_{A-1}$ in the even case and
$U_A-U_{A-1}$ in the odd case. These standard identities can also be
obtained from the Chebyshev recurrence; see \cite[Chapter~18]{DLMF}.

The single-label coefficient is
\begin{equation}\label{eq:core-source}
 [s^a]U_s(u,v,w)=\frac{u^{1-\alpha}(vw)^\alpha}{a}
 [x^A]f(u^2x)P(v^2x)P(w^2x).
\end{equation}
For completeness, one coefficient derivation is as follows. In a
three-type full binary tree for \eqref{eq:quadratic-resolvent}, types
$0,1,2$ correspond to $U,V,W$, respectively. An internal vertex of one
type has one child of each other type; the child types specify their
two positions, with no additional ordering choice. If the
internal type counts are $(r_0,r_1,r_2)$ and $a=r_0+r_1+r_2>0$, its
coefficient, for a root of type $0$, is
\begin{equation}\label{eq:binary-count}
 \frac{r_0a}{(r_1+r_2+1)(r_0+r_2)(r_0+r_1)}
 \binom{r_1+r_2+1}{r_0}
 \binom{r_0+r_2}{r_1}\binom{r_0+r_1}{r_2}.
\end{equation}
It is zero if $r_0=0$. To obtain this formula, set
$F_j=1+z_jF_kF_l$, and apply multivariate Lagrange inversion to $F_0$.
The determinant multiplying
$(1+x_0)^{r_1+r_2+1}(1+x_1)^{r_0+r_2}(1+x_2)^{r_0+r_1}$ is
\[
 1-\sum_{j<k}\frac{x_jx_k}{(1+x_j)(1+x_k)}
   -\frac{2x_0x_1x_2}{(1+x_0)(1+x_1)(1+x_2)}.
\]
On taking coefficients, its numerator over the three binomial upper
indices is $r_0(r_0+r_1+r_2)$. This gives
\eqref{eq:binary-count}, with ordinary binomials enforcing the
nonnegative leaf counts. The leaf exponents are
$(a+1-2r_0,a-2r_1,a-2r_2)$. Substituting
$r_0=A+\alpha-h$, $r_1=A-j$, $r_2=A-k$, where $h+j+k=A$,
and cancelling factorials gives exactly
$a^{-1}f_hP_jP_k$ from \eqref{eq:source-coefficients}.
This proves \eqref{eq:core-source}, including $a=1$.

\subsection{A residue computation for a forest}
Put $n=a+b$, $\epsilon=n\bmod2$, and
\begin{equation}\label{eq:physical-parameters}
 d=\lfloor n/2\rfloor-i,\quad R=d+\epsilon,\quad
 \beta=2i+1-\epsilon,\quad
 t_0=\lfloor(\alpha+b)/2\rfloor,\quad
 \delta=t_0+\epsilon-\alpha.
\end{equation}
In the full binary interpretation of \eqref{eq:two-label-composition},
there are $n$ internal vertices. Its leaf exponents have the same
parities as in the single-label case. The original slice is consequently
\begin{equation}\label{eq:leaf-slice}
 [u^\beta s^at^b]U_s(U_t,V_t,W_t)
   =(vw)^\epsilon\sum_{q=0}^{d}q_qv^{2q}w^{2(d-q)},
 \qquad Q_{a,b,i}(x)=\sum_{q=0}^{d}q_qx^q.
\end{equation}
Here and below an impossible coefficient is zero. In particular $d<0$
is impossible, and $R=0$ is impossible because the root of a nonempty
binary tree is internal and of type $0$. Thus a nonzero slice has
$d\ge0$ and $R\ge1$. Its other internal counts $r_1,r_2$ satisfy
$r_1+r_2=n-R=d+2i$ and $r_1,r_2\le\lfloor n/2\rfloor$;
hence both are at least $i$.

We compute the forest attached to one core monomial in
\eqref{eq:core-source}. Let its exponents be
\[
 \ell_0=2h+1-\alpha,\qquad
 \ell_1=2j+\alpha,\qquad \ell_2=2k+\alpha,
 \qquad h+j+k=A.
\]
In \eqref{eq:quadratic-resolvent} eliminate $V_t,W_t$ using $z=tU_t$.
With
\begin{equation}\label{eq:forest-coordinates}
 a_z=v+zw,\quad b_z=w+zv,\quad N=a_zb_z,\quad g=1-z^2,
\end{equation}
we obtain
\begin{equation}\label{eq:forest-inverse}
 V_t=a_z/g,\quad W_t=b_z/g,\quad
 u=z/t-tN/g^2.
\end{equation}
Define
\begin{equation}\label{eq:forest-J}
 J=1-zN'/N-4z^2/g.
\end{equation}
For $\beta\ge1$, a formal residue change in $u$ gives
\begin{align}\label{eq:forest-residue}
 &[u^\beta t^b]U_t^{\ell_0}V_t^{\ell_1}W_t^{\ell_2}\\
 &=[z^{C-h}]\frac{N^l a_z^{\ell_1}b_z^{\ell_2}}
                         {g^{2l+\ell_1+\ell_2}}
 \left\{\binom{\beta+l-1}{l}
             +\binom{\beta+l-1}{l-1}J\right\},\notag\\[-2pt]
 &\hspace{30mm}l=h+\delta-i,\qquad C=t_0+i.\notag
\end{align}
The right side is zero when $l<0$. Here is an explicit verification
of the coefficient and the Jacobian. In the residue for $[u^\beta]$,
\[
 u^{-\beta-1}=(z/t)^{-\beta-1}
  \sum_{l\ge0}\binom{\beta+l}{l}
             t^{2l}N^lz^{-l}g^{-2l},\qquad
 du=t^{-1}\bigl(1-t^2(N/g^2)'\bigr)\,dz.
\]
The first part of $du$ selects
$l=(b-\beta+\ell_0)/2=h+\delta-i$. The second part selects $l-1$,
and, after restoring the common coefficient $[z^{C-h}]$, multiplies
by $zN'/N+4z^2/g$. Pascal's identity then gives
\eqref{eq:forest-residue}. This computation takes place in formal
Laurent series over the rational function field in $v,w$; it is valid
$t$-adically because $U_t=u+O(t)$. Substitution $z=tU_t$ merely
reindexes the two extracted powers. Since the starting forest
coefficient is a polynomial, identities obtained this way extend to
all $v,w$ after clearing the displayed denominators.

\subsection{Compression and the exact scalar numerator}
Assume first that $\beta\ge1$. Set
\begin{equation}\label{eq:compression-parameters}
 \begin{aligned}
 c_0&=t_0+i-\alpha,&
 r&=\max(0,i-\delta),& K&=A-r,& s&=i-r,\\
 c&=C-r,&\gamma&=\max(\delta-i,0),&
 \kappa&=\gamma+\alpha,&p&=2(K+\kappa).
 \end{aligned}
\end{equation}
In particular $c_0\ge0$. The two binomials in
\eqref{eq:forest-residue} compress $f$ to
\begin{equation}\label{eq:compressed-source}
 \widehat f(x)=\sum_h\binom{c_0+h}{\beta-1}f_hx^h=x^r\phi(x),
 \qquad
 \phi_\ell=\binom{c_0+r+\ell}{\beta-1}f_{r+\ell}.
\end{equation}
Every coefficient of $f$ through its degree is positive. Thus $r$ is
exactly the zero order of $\widehat f$, $\phi(0)>0$, and
\begin{equation}\label{eq:source-bounds}
 \begin{gathered}
 \deg\phi=m=K+\alpha-1,\qquad
 K\ge1-\alpha,\qquad \kappa\ge\alpha,\\
 c=\min(t_0+i,b),\qquad K+\kappa=R,\qquad
 \beta=c-\kappa+2r+1.
 \end{gathered}
\end{equation}
To check these identities without a case hidden at equality, use
$i\le\delta$: $r=0$, $c=t_0+i$, $\gamma=\delta-i$; and
$i\ge\delta$: $r=i-\delta$, $c=t_0+\delta=b$,
$\gamma=0$. Also $R\ge1$ implies $r\le\deg f$.

The polynomial $\phi$ has only strictly negative zeros. Indeed
\[
 \frac1{(\beta-1)!}\left(\frac d{dx}\right)^{\beta-1}
       (x^{c_0}f(x))=x^{\delta-i}\widehat f(x).
\]
Differentiation preserves real nonpositive zeros, and the exact zero
order just computed removes all zeros at zero. Negative powers in
this displayed identity mean a cancelled common monomial, not a
stability assertion about a Laurent polynomial. The other binomial
in \eqref{eq:forest-residue} gives the inseparable companion
\begin{equation}\label{eq:Euler-pair}
 \sum_h\binom{c_0+h}{\beta}f_hx^h
      =x^r\frac{(\gamma+\theta_x)\phi(x)}{\beta},
 \qquad \theta_x=x\partial_x.
\end{equation}
This follows coefficient by coefficient from the ratio $l/\beta$ of
the two binomials, with $l=\gamma+\ell$ after $h=r+\ell$.

Define the homogeneous source of degree $K$
\begin{equation}\label{eq:homogeneous-source}
 F(U,V,W)=[x^K]\phi(Wx)P(2Ux)P(2Vx).
\end{equation}
It has nonnegative coefficients, positive pure $U$ and $V$
coefficients, and $W$-degree $m$. It is stable: factor the three
negative-rooted polynomials into factors $1+\eta Ux$,
$1+\eta Vx$, $1+\eta Wx$, where $\eta>0$. Such factors are jointly
stable in the right half-planes, and coefficient extraction preserves
stability or gives zero. The positive coefficients exclude zero.
For $K=0$ the source is a positive constant. Crucially, the two side
factors in \eqref{eq:homogeneous-source} remain the original degree-$A$
polynomial $P$.

Set $v=\rho,w=1$ in \eqref{eq:forest-coordinates}, and introduce an
independent additive marker $\omega$:
\begin{equation}\label{eq:G-H-J}
 \begin{split}
 G(z,\omega)&=F((\rho+z)^2,(1+\rho z)^2,2(z+\omega)N),\\
 H(z)&=N^\kappa G(z,0),\\
 J_0(z)&=N^{\kappa-1}\{\gamma G(z,0)+zG_\omega(z,0)\}.
 \end{split}
\end{equation}
When $\kappa=0$, $\gamma=\alpha=0$ and every term of $G_\omega$
contains $N$; hence $J_0$ is still a polynomial. Summing
\eqref{eq:forest-residue}, with \eqref{eq:compressed-source} and
\eqref{eq:Euler-pair}, proves the exact identity
\begin{equation}\label{eq:Y-raw}
 \begin{split}
 Y(\rho)&=\beta L_{c,p}H
             +\rho L_{c,p-1}J_0-4L_{c-2,p+1}(NJ_0)\\
 &=a\beta2^K\rho^\epsilon Q_{a,b,i}(\rho^2).
 \end{split}
\end{equation}
Here $L_{c,p}$ is \eqref{eq:functional}. To verify every normalization,
a source monomial $\phi_\ell P_jP_k$ with $j+k+\ell=K$
contributes to $G(z,0)$ the term
\[
 2^K\phi_\ell P_jP_kz^\ell
       N^\ell(\rho+z)^{2j}(1+\rho z)^{2k}.
\]
The denominator in \eqref{eq:forest-residue} has exponent
$2(A+\delta-i+\alpha)=p$, and its numerator has the common
factor $N^\kappa$. The companion multiplies this term by
$(\gamma+\ell)/\beta$. Finally
\[
 JN=\rho g-4z^2N/g,
\]
which gives exactly the three terms of \eqref{eq:Y-raw}.
The factor $a^{-1}$ comes from \eqref{eq:core-source}, $2^{-K}$
from \eqref{eq:homogeneous-source}, and $\beta^{-1}$ from the
companion. The parity factor is $\rho^\epsilon$ in
\eqref{eq:leaf-slice}. This direct derivation uses neither a square
root nor an endpoint quotient.

\section{The marked operator and its complete finite symbol}\label{sec:assembly}

\subsection{Transporting the two correlated sources}
For $p\ge1$ put $D_p=(1-\rho^2)\partial_\rho+p\rho$, and retain
the polynomials $M_n^q$ from \eqref{eq:meixner-generating}, with
$M_n^q=0$ for $n<0$. Write $\theta_\lambda=\lambda\partial_\lambda$.
Define
\begin{equation}\label{eq:stable-source-pair}
 h(\rho,\lambda)=\rho^\kappa F(\rho^2,1,2\lambda\rho),\quad
 j=(\gamma+\theta_\lambda)h/\rho,\quad
 L=D_ph-(\rho^2+1)j.
\end{equation}
These are polynomials, including $\kappa=0$: the marked terms then
supply the required factor $\rho$. The source pair satisfies
\begin{equation}\label{eq:hL-stable}
 h+yL\text{ is jointly stable},\qquad
 \deg_\rho(h+yL)\le p,\quad\deg_\lambda(h+yL)\le m.
\end{equation}
Indeed homogeneity gives
$h=\rho^{K+\kappa}F(\rho,1/\rho,2\lambda)$, proving stability.
Euler's identity for $F$ gives
\begin{equation}\label{eq:L-ratio}
 \frac Lh=\alpha(\rho+1/\rho)
       +2\frac{F_U+F_V}{F}(\rho,1/\rho,2\lambda).
\end{equation}
Every nonzero logarithmic derivative in the right side has
nonnegative real part in the right half-planes: fix the other
variables and factor in that variable, whose zeros have nonpositive
real part. Thus $1+yL/h$ cannot vanish for $y\in\RHP$. In the
constant-source boundary $\alpha=1$ supplies the first term; zero
logarithmic derivatives cause no difficulty. To check the degree
bound, on a monomial $U^jV^kW^\ell$ of $F$ one has
\[
 \frac{L\text{ on that monomial}}{h\text{ on that monomial}}
       =\frac{2j+\alpha}{\rho}+(2k+\alpha)\rho.
\]
When $\kappa\ge1$ the degree is at most $p$. When $\kappa=0$,
$\alpha=0$, and the potentially excessive top-degree term has $k=0$
and coefficient zero. This proves the degree bound also on that edge.

The exact flow of $D_p$ is
\begin{equation}\label{eq:flow}
 e^{\operatorname{arctanh}(z)D_p}f(\rho)
   =\frac{(1+\rho z)^p}{g^{p/2}}
                 f\left(\frac{\rho+z}{1+\rho z}\right).
\end{equation}
It follows by differentiating in $\operatorname{arctanh}z$ and
checking the initial value. In particular, writing
$h_\ell=[\lambda^\ell]h$, $L_\ell=[\lambda^\ell]L$, the raw
identity \eqref{eq:Y-raw} becomes
\begin{equation}\label{eq:Y-Meixner}
 Y=\sum_{\ell\ge0}\left\{
 (2r+1-\alpha+2\ell)M_{c-\ell}^{p}(D_p)h_\ell
 +2(K+\alpha-\ell)M_{c-\ell-2}^{p+2}(D_p)h_\ell
 +M_{c-\ell-1}^{p+2}(D_p)L_\ell\right\}.
\end{equation}
We give the algebra because commuting multiplication by $\rho$ with
$D_p$ would change the formula. The transport of $H$ uses degree $p$;
that of $J_0$ uses degree $p-2$ and source $j$. Thus the $\ell$th
layer of \eqref{eq:Y-raw}, with $n=c-\ell$, is
\[
 \beta M_n^p(D_p)h_\ell+
 \rho M_n^p(D_{p-2})j_\ell
 -4M_{n-2}^{p+2}(D_p)(\rho j_\ell).
\]
The weighted product rule
$D_{a+b}(fg)=(D_af)g+f(D_bg)$ and
\[
 e^{-\operatorname{arctanh}(z)D_2}\rho
       =\frac{\rho(1+z^2)-(\rho^2+1)z}{g}
\]
turn its last two terms into
\[
 M_n^{p+2}(D_p)(\rho j_\ell)
 -M_{n-1}^{p+2}(D_p)((\rho^2+1)j_\ell)
 -3M_{n-2}^{p+2}(D_p)(\rho j_\ell).
\]
Use $\rho j_\ell=(\gamma+\ell)h_\ell$,
$L_\ell=D_ph_\ell-(\rho^2+1)j_\ell$, and the generating-function
identities
\[
 nM_n^{p+2}(x)=xM_{n-1}^{p+2}(x)+(p+n)M_{n-2}^{p+2}(x),\qquad
 M_n^p=M_n^{p+2}-M_{n-2}^{p+2}.
\]
The coefficient of $M_n^p h_\ell$ is
$\beta+\gamma+\ell-n=2r+1-\alpha+2\ell$; that of
$M_{n-2}^{p+2}h_\ell$ is
$p-2\gamma-2\ell=2(K+\alpha-\ell)$.
This proves \eqref{eq:Y-Meixner} for all layers, including $n=0,1$
under the negative-index convention.

\subsection{The complete algebraic symbol}
We now prove preservation of the complete expression
\eqref{eq:Y-Meixner}. Put
$a_0=2r+1-\alpha\ge0$ and $b_0=K+\alpha=m+1$.
Suppose first that $m\ge1$. By \eqref{eq:source-bounds},
\[
 1\le m\le p/2,\qquad D=p+m-1,
\]
so Theorem~\ref{thm:kernel} applies at every coefficient index.
Let $\rho,u,t_1,\ldots,t_m\in\RHP$, and set
\[
 V=\frac{1+\rho u}{\rho+u},\qquad
 T(z)=\prod_{j=1}^m(1+t_jz),\qquad
 H_*(z)=(1+Vz)^pT(z),\qquad
 \Theta=\sum_jt_j\partial_{t_j}.
\]
The number $V$ lies in $\RHP$: its Cayley transform is the product
of the two disk quantities $(\rho-1)/(\rho+1)$ and
$(u-1)/(u+1)$. The same observation proves joint stability of
$1+Vz$ and $1+t_jz$. The flow identity gives
\[
 M_n^q(D_p)(\rho+u)^p
   =(\rho+u)^p[z^n]g^{-(p+q)/2}(1+Vz)^p.
\]
Consequently the complete marked symbol, after division by
$(\rho+u)^p$, is $P_0+yP_1$, where
\begin{equation}\label{eq:full-symbol}
 P_1=L_{c-1,p+1}H_*,\qquad
 P_0=(a_0+2\Theta)L_{c,p}H_*
             +2(b_0-\Theta)L_{c-2,p+1}H_*.
\end{equation}
For $H_j=(1+Vz)^p\prod_{k\ne j}(1+t_kz)$, expansion of $\Theta$
gives the useful exact decomposition
\begin{align}\label{eq:quotient-decomposition}
 P_0={}&a_0L_{c,p}H_*+2L_{c-2,p+1}H_*\notag\\
 &+2\sum_j\{t_jL_{c-1,p}H_j+L_{c-2,p+1}H_j\},\\
 P_1={}&L_{c-1,p+1}H_j+t_jL_{c-2,p+1}H_j.\notag
\end{align}
If $c\ge1$, $P_1$ is stable and nonzero by
Lemma~\ref{lem:functional}; its positive coefficients show it is not
the zero polynomial for any extraction order. The ratio of the first
term of \eqref{eq:quotient-decomposition} to $P_1$ has nonnegative
real part by the cross-weight assertion of Lemma~\ref{lem:pairs}.
The applicable degree bound is $p+m+1\le2p$. The ratio of the second
term has nonnegative real part by the same-weight adjacent assertion,
using its reciprocal; it is zero if $c<2$.

For each summand use Theorem~\ref{thm:kernel} with $n=c-1$ and
$\deg_zH_j=D$. Its finite algebraic symbol and the symbol theorem
\cite[Theorem~3.1]{BB2009}, with the other variables retained, give
stability or zero of
\[
 t_jL_{c-1,p}H_j+L_{c-2,p+1}H_j
       +y\{L_{c-1,p+1}H_j+t_jL_{c-2,p+1}H_j\}.
\]
The expression in braces is $P_1$. Therefore the summand divided by
$P_1$ has nonnegative real part: a negative real part would allow a
$y\in\RHP$ making the displayed polynomial zero. Summing all these
ratios proves $\Rea(P_0/P_1)\ge0$, and hence $P_0+yP_1$ is stable.
For $c=0$, directly $P_1=0$ and $P_0=a_0$, with the zero case allowed.

To identify the symbol orientation, apply the operator in
\eqref{eq:Y-Meixner} to
$(\rho+u)^p(\lambda+v)^m(y+w)$. Its symbol is obtained from
$(\rho+u)^p(P_0+yP_1)$ by putting all $t_j=1/v$, replacing $y$ by
$1/w$, and multiplying by $v^mw$. Inversion preserves $\RHP$, so
this symbol is stable or zero. The finite-box symbol theorem now
applies to the actual input $h+yL$ in \eqref{eq:hL-stable}. It proves
that the complete $Y$ is stable or zero; no sum of separately preserved
marker layers has been used.

If $m=0$, take $T=1$ in \eqref{eq:full-symbol}. There are no summands
in \eqref{eq:quotient-decomposition}; the cross-weight and same-weight
pairs alone prove the result. Their degree condition is $p+1\le2p$,
valid since $p=2R\ge2$. Thus this includes $K=0$, constant $\phi$,
and vanishing companions. All cases with $\beta\ge1$, including
$i=0$ when $n$ is even, are covered.

\subsection{The branch \texorpdfstring{$\beta=0$}{beta = 0}}\label{sec:beta-zero}
The remaining case is $i=0$, $\epsilon=1$. Then
$c=t_0$, $K=A$, and $\delta=c+1-\alpha\ge1$. Use $\phi=f$ and
\eqref{eq:homogeneous-source}, without compression. The forest
residue remains valid with $\beta=0$: now
$l=h+\delta\ge1$, the first binomial term is zero, and the second is
one. Thus, with $G=F((\rho+z)^2,(1+\rho z)^2,2zN)$ and
$p=2(A+c+1)$, the exact identity is
\begin{equation}\label{eq:beta-zero-raw}
 Y_0=[z^c]g^{-p}N^{c+1}GJ
       =a2^A\rho Q_{a,b,0}(\rho^2).
\end{equation}
This gives a separate formula rather than dividing by $\beta$.

If $c=0$, \eqref{eq:beta-zero-raw} is
$Y_0=\rho F(\rho^2,1,0)=\rho^{A+1}F(\rho,1/\rho,0)$,
which is stable. For $c>0$, an integration by parts in the formal
coefficient gives
\begin{equation}\label{eq:beta-zero-differential}
 Y_0=\frac1c L_{c-1,p+1}
     \left\{N^cD_{4(A+1)}^{(z)}(NG)\right\},\qquad
 D_q^{(z)}=(1-z^2)\partial_z+qz.
\end{equation}
Indeed put $\Phi=N/g^2$ and $\Psi=NG/g^{2A+2}$. Then
$Y_0=[z^c]\Phi^c\Psi(1-z\Phi'/\Phi)$, and
$[z^c]z(\Phi^c\Psi)'=c[z^c]\Phi^c\Psi$ gives
$Y_0=c^{-1}[z^{c-1}]\Phi^c\Psi'$. Differentiating $\Psi$ is exactly
\eqref{eq:beta-zero-differential}.

We verify joint stability of its polynomial numerator directly.
For $\rho,z\in\RHP$, $a_z/b_z\in\RHP$, by the same disk calculation
used above, and
\[
 G=N^A F(a_z/b_z,b_z/a_z,2z).
\]
Consequently $NG$ is jointly stable in $z,\rho$. Its degree in $z$
is at most $2+2A+m\le3A+2<4(A+1)$. If a stable polynomial $P(z)$
has degree $e\le q$ and roots $-a_j$ with $\Rea a_j\ge0$, then
\begin{equation}\label{eq:D-logarithmic}
 \frac{D_q^{(z)}P}{P}
    =\sum_{j=1}^{e}\frac{1+a_jz}{z+a_j}+(q-e)z.
\end{equation}
Each summand has nonnegative real part on $\RHP$, since
\[
 \Rea\frac{1+a_jz}{z+a_j}
 =\frac{\Rea z(1+|a_j|^2)+\Rea a_j(1+|z|^2)}{|z+a_j|^2}>0.
\]
Thus $D_q^{(z)}$ preserves joint stability on this degree range;
the nonzero constant case is immediate as well. Applying it to $NG$,
and multiplying by $N^c$, proves stability of the numerator of
\eqref{eq:beta-zero-differential}. Its degree is at most
$2c+3A+3<2(p+1)$. Lemma~\ref{lem:functional} therefore proves that
$Y_0$ is stable or zero. This argument includes $a=1$, where $A=0$
and $F=1$, and places no upper bound on $c$.

\subsection{Conclusion}
For a nonzero original slice, \eqref{eq:Y-raw} or
\eqref{eq:beta-zero-raw} supplies a nonzero stable polynomial equal
to a positive constant times $\rho^\epsilon Q_{a,b,i}(\rho^2)$.
If a nonzero zero of this polynomial were not imaginary, its negative
would be another zero and one of the pair would lie in $\RHP$.
Therefore every nonzero zero is imaginary, and every zero of $Q$ is
nonpositive real. A zero of $Q$ at zero is allowed; nonzero constants
require no root argument. The impossible $d<0$ and $R=0$ slices were
removed before normalizing the source, and all other zero outputs are
permitted by the stability-or-zero convention. This proves
Theorem~\ref{thm:main}.

\appendix
\section{The formal statement}
\label{sec:formal}

Theorem~\ref{thm:main} has a Lean formalization in which
\texttt{Schett.Q} is defined by the finite sum over the original
weakly increasing plane trees. The hypotheses of the formal declaration
\href{https://github.com/eiwoqu/schett-polynomials/blob/97557e422bb9210a8f7d562da721ec82a7b0d58e/companion/formal/project/Schett/Final.lean}{\texttt{Schett.twoLabel\_nonpositiveRealZeros}}
are $a,b,i\in\NN$, $a,b>0$ and $Q_{a,b,i}\ne0$.
Here the conclusion quantifies over complex zeros and asserts zero
imaginary part and nonpositive real part. Natural-number division in
the definition of $Q$ implements the two floor functions in
\eqref{eq:Q-definition}.

The formalization uses Lean~4.35.0 and pinned library revisions.
The companion reproducibility note gives the source manifest,
theorem correspondence and verification procedure. The present
exposition replaces the formalization's proof of the scalar
coefficient-functional lemma by the hypergeometric specialization
described above. The direct residue calculation and the zero-count
argument in Section~\ref{sec:assembly} also reorganize the frozen
proof. Thus the final combinatorial theorem is formally verified,
but these rewritten derivations are not claimed to be step-by-step
transcriptions of the Lean proof.

\section*{Verification and availability}
The \href{https://github.com/eiwoqu/schett-polynomials/releases/tag/v1.0.0}{public release of \texttt{eiwoqu/schett-polynomials} (v1.0.0)}
includes the manuscript, formalization and
\href{https://github.com/eiwoqu/schett-polynomials/blob/97557e422bb9210a8f7d562da721ec82a7b0d58e/REPRODUCIBILITY.md}{reproduction instructions}.
The \href{https://github.com/eiwoqu/schett-polynomials/blob/97557e422bb9210a8f7d562da721ec82a7b0d58e/VERIFICATION.md}{local check of 22 December 2026}
rebuilt all 131 Lean source files in the supplement, checked the
type of the final theorem and replayed 127 proof modules and their
aggregate with the Lean kernel. This check reused upstream dependencies
and did not test installation on a clean machine.

\section*{Related results}
The three-series forest substitution~\eqref{eq:quadratic-resolvent}
also appears in~\cite{Plane} and in Schubr~\cite[\S\S2--3]{Schubr},
who uses multivariate Lagrange inversion for the forest coefficients.
Schubr and the present paper both use Meixner--Pollaczek polynomials. Schubr's angular
kernel preserves real-rootedness for a single row. For prefixes of
sizes four and five, Schubr combines rows using Jacobi
matrices~\cite[\S\S6--8]{Schubr}. Here Theorem~\ref{thm:kernel}
controls a mixed kernel acting on the correlated sources of
Section~\ref{sec:sources} for arbitrarily large $a$.

In our notation Schubr's prefix results include $a\le5$ with
arbitrary $b$, and~\cite{Six} includes $a=6$.
Three-variable stability for a repeated least label followed by
singletons~\cite{Plane} covers arbitrary $a$ with $b=1$.
For arbitrary multiplicity lists, \cite{Top} reports restricted
slice results and exact enumeration through size~26.
Podoliako~\cite[\S4.4]{Pod} reports exact tests for two labels
through $a+b=52$. Theorem~\ref{thm:main} covers every nonzero
slice with both multiplicities unbounded. We claim no priority
and leave the general multiset conjecture unresolved.

\section*{Contributions and use of generative AI}
Xuchen Zhang directed the mathematical scope, proof development,
verification, editing and release. OpenAI Codex contributed to
mathematical exploration, construction of the proof, Lean formalization,
computational checks, comparison with earlier work, drafting and
editing. Kimi Code assisted with English exposition and proof
transitions. The manuscript has not undergone peer review.

\noindent\textcopyright\ 2026 Xuchen Zhang.
The original text is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}